\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}\usepackage[utf8]{inputenc}
\usepackage[sc]{mathpazo}
\usepackage[a4paper,margin=1.15in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,tikz,tikz-cd,enumitem,booktabs,array,microtype,fancyhdr}
\usepackage[round,authoryear]{natbib}
\usepackage[colorlinks,linkcolor=ink,urlcolor=ink,citecolor=ink]{hyperref}
\definecolor{ink}{HTML}{1F4E5F}\definecolor{warn}{HTML}{A8471A}
\hypersetup{pdftitle={Regions and Coverings: Point-Free Geometry from Whitehead to Grothendieck},pdfauthor={John Hessler}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\dn}{\mathord{\downarrow}}
\newcommand{\up}{\mathord{\uparrow}}
\newcommand{\way}{\mathord{\Downarrow}}
\newcommand{\Dn}{\mathcal D}
\newcommand{\Sh}{\mathrm{Sh}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\RI}{\mathrm{RI}}
\newcommand{\RO}{\mathrm{RO}}
\newcommand{\R}{\mathbb R}
\newcommand{\Set}{\mathbf{Set}}
\newcommand{\nn}{{\neg\neg}}
\newcommand{\Jd}{J_{\nn}}
\newcommand{\Jc}{J_{\ll}}
\DeclareMathOperator{\intr}{int}\DeclareMathOperator{\cl}{cl}\DeclareMathOperator{\Spec}{Spec}
\setlist{itemsep=2pt,topsep=4pt}
\title{\textbf{Regions and Coverings}\\[4pt]\large Point-Free Geometry from Whitehead to Grothendieck}
\author{John Hessler\\ \small Relic \{Code\} Lab\\ \small\href{mailto:jhessle1@jhu.edu}{jhessle1@jhu.edu}}
\date{}
\begin{document}\maketitle
\begin{abstract}\noindent
Two traditions describe space without points. One runs from Whitehead, de Laguna and Tarski to present-day mereotopology, and takes regions, parthood and contact as primitive. The other runs from Grothendieck to locale theory and topos theory, and takes coverings as primitive. They are usually reviewed separately. This paper reviews them together and argues that the notion of a Grothendieck topology is their common measure. On a partial order of regions, a Grothendieck topology says when a family of parts suffices to make up a region, and different answers yield different theories. The dense topology yields classical mereology: Strong Supplementation is exactly the condition that this topology be subcanonical, and mereological fusion is exactly covering. A contact relation yields a second, more demanding topology whose points are the maximal round filters, and whose smallest dense part is the mereology one started from. Whitehead's own points are compared with these, and a compact space is described in which his definition yields no points at all. I then show how the well-known conflict between gunk and measure looks when additivity is relativised to a topology, and what is added when coverings are allowed to be maps rather than inclusions, as Grothendieck required. The philosophical conclusion is that regions and their order do not determine a space. The notion of covering is a further primitive, and a good deal of the debate about pointless space turns on it.
\end{abstract}
\tableofcontents
\newpage

\section{Introduction}

The phrase ``point-free'' names two bodies of work that have surprisingly little to do with one another.

The first begins with Whitehead. In \emph{The Principles of Natural Knowledge} \citeyearpar{whitehead1919} and \emph{The Concept of Nature} \citeyearpar{whitehead1920} he proposed that points are not found in experience but abstracted from it, and that geometry should start from extended things and the relation of one extending over another. \citet{delaguna} and \citet{tarski1929} gave the idea mathematical form, and \emph{Process and Reality} \citeyearpar{whitehead1929} rebuilt it on a relation of connection between regions. The descendants of this work are the calculus of individuals, mereotopology, and the theory of contact algebras. It has been pursued by philosophers, logicians and computer scientists, and it is still active \citep{vakarelov,gruszczynski}.

The second begins with Grothendieck. Around 1960 he needed a cohomology theory for algebraic varieties over arbitrary fields, for which the available topology was too coarse. His solution was to notice that sheaf theory never uses the points of a space, and hardly uses its open sets. It uses only the information about which families of open sets \emph{cover} which others. If one axiomatises covering directly, one can speak of sheaves on any category whose objects are thought of as pieces of space. The result is the notion of a Grothendieck topology, and the category of sheaves for such a topology is a topos \citep{sga4}. Locale theory, in which a space is identified with its lattice of open sets, is the special case in which the pieces are ordered by inclusion \citep{isbell,johnstone1982,picadopultr}.

Both traditions deny that a space is a set of points. Beyond that the literatures rarely meet. Recent surveys on each side illustrate the separation. Vickers's survey of Grothendieck's generalised spaces is concerned with toposes, sites and geometric logic, and mereology does not appear among its topics \citep{vickers2022}. Gruszczyński's study of Whitehead's points mentions frames and locales as a different extension of the same initial situation and sets them aside \citep{gruszczynski}. Workers on de Vries duality present the region-based approach as an alternative to point-free topology \citep{massas}.

This paper reviews the two traditions together. Its thesis is simple to state:

\begin{quote}
\emph{A theory of regions becomes a theory of space only when it says which families of parts suffice to make up a region. A Grothendieck topology is exactly such a specification. The main systems of point-free geometry differ in the topology they adopt, usually without saying so.}
\end{quote}

The thesis has a precise content, which is developed in Sections \ref{sec:poset}--\ref{sec:points}. On a partially ordered set of regions there are in general many Grothendieck topologies. One of them, the \emph{dense} topology, turns out to encode classical mereology completely. Another is built from contact, and encodes mereotopology. A third is the familiar topology of open covers. These have different sheaves, different points and different theories of measure, although the regions and their parthood relation may be the same. Section \ref{sec:beyond} asks what happens when the ``pieces'' are no longer parts, which is the step that made Grothendieck's idea so much more powerful than Whitehead's. Section \ref{sec:phil} draws philosophical conclusions and lists open problems.

\paragraph{What is and is not new.} This is a review, and almost all of its ingredients are known to specialists. That posets with coverings present locales, that the dense topology on a poset yields its Boolean completion, that classical mereologies are complete Boolean algebras without zero, and that contact algebras of the right kind correspond to compact Hausdorff spaces are all standard. I have not found the comparison itself carried out in the sources consulted, in particular the statements of Theorems \ref{thm:ssp}, \ref{thm:fusion}, \ref{thm:contact} and \ref{thm:booleanisation} as statements \emph{about mereology}, or Proposition \ref{prop:cube}. Some may well be folklore, and I make no claim of priority. Two earlier attempts to join the traditions should be mentioned. \citet{epperson} combine Whitehead's mereotopology with sheaf theory and Boolean localisation in an interpretation of quantum mechanics. Their subject is the relation between quantum events and their measurement contexts, whereas mine is the axioms of mereology and mereotopology themselves. \citet{protin}, in the course of a wide-ranging set of notes, suggests that covering sieves may be read as generalised fusions, and offers this as a plausible analogy. Theorem \ref{thm:fusion} shows that for one particular topology it is more than an analogy.

\paragraph{Formal verification.} The statements of Theorem \ref{thm:contact}, Proposition \ref{prop:ext}, Theorem \ref{thm:booleanisation}, Theorem \ref{thm:points} and Proposition \ref{prop:cube} have been formalised and proved in the proof assistant Lean 4 (version 4.20.0) with its mathematical library Mathlib. The proofs use no axioms beyond Lean's standard ones. The printed proof of Proposition \ref{prop:cube} follows the formal one. The others sometimes take a different route to the same statement. The remaining results of the paper have not been formalised. Nor, of course, can a formal check show that the definitions capture what Whitehead or Grothendieck intended. The Lean files accompany the paper.

\paragraph{Conventions.} The reader is assumed to know elementary logic, partial orders and Boolean algebras, and to have some acquaintance with topology. Categories appear in earnest only in Section \ref{sec:beyond}. Short proofs are given in full when the argument itself is instructive, and otherwise references are given. The reasoning is classical throughout. This is a real limitation, since much of the interest of point-free topology is constructive, and I return to it in Section \ref{sec:phil}.

\section{Two origins}\label{sec:origins}

\subsection{Regions: Whitehead, de Laguna, Tarski}

Whitehead's first system takes events as primitive, with a relation of \emph{extending over}. A point is to be constructed by the ``method of extensive abstraction''. One considers sets of regions nested within one another like Russian dolls and converging to nothing extended. Different nests may converge in the same way, so the ideal object is identified with a class of equivalent nests. Points are those ideal objects that are, in a suitable sense, minimal.

The early system had a defect, which de Laguna noticed. If nesting means only inclusion, a sequence of discs may shrink while always touching the same point of a common boundary. Such a sequence converges to that point ``from inside'', and inequivalent nests can then approach the same point from different sides. \citet{delaguna} accordingly took a primitive relation of a more topological character. In \emph{Process and Reality} Whitehead took over the criticism. The primitive is now \emph{extensive connection}, $C(x,y)$, which holds when regions overlap or merely touch. From it he defined parthood, overlap, external connection and \emph{non-tangential inclusion}: $x$ is non-tangentially included in $y$ when $x$ is a part of $y$ that does not reach the boundary of $y$. Abstractive sets are required to be nested non-tangentially. Figure \ref{fig:nests} shows the difference.

\begin{figure}[ht]\centering
\begin{tikzpicture}[every node/.style={font=\small}]
\foreach \r/\c in {1.5/8,1.05/16,0.68/26,0.38/40,0.16/60}
  \draw[ink,fill=ink!\c] (0,\r-1.5) circle (\r);
\fill[warn] (0,-1.5) circle (1.8pt);\node[warn,below=2pt] at (0,-1.5) {common boundary point};
\node[font=\small\bfseries] at (0,1.95) {Tangential nesting};
\begin{scope}[xshift=6.4cm]
\foreach \r/\c in {1.5/8,1.05/16,0.68/26,0.38/40,0.16/60}
  \draw[ink,fill=ink!\c] (0,0) circle (\r);
\node[below=2pt] at (0,-1.5) {each disc well inside the last};
\node[font=\small\bfseries] at (0,1.95) {Non-tangential nesting};
\end{scope}
\end{tikzpicture}
\caption{Two nests of discs. On the left every disc touches the same boundary point, and the nest converges to it from one side only. On the right there is clear space between each disc and the next. Whitehead's later definition admits only nests of the second kind.}\label{fig:nests}
\end{figure}

This history already contains the main structural fact about the region-based tradition: it has \emph{two} levels. At the first there is only parthood. The theory of parthood as such is mereology, developed by Leśniewski from 1916 and by Leonard and Goodman in the calculus of individuals \citep{simons,varzi}. At the second level there is something further, contact or non-tangential inclusion, that parthood does not provide. \citet{tarski1929} showed that Euclidean geometry can be recovered over mereology by adding the single primitive \emph{sphere}. \citet{grzegorczyk} gave axioms for parthood and separation together with a definition of point. \citet{clarke1981,clarke1985} axiomatised a version of Whitehead's connection. \citet{biacino1991} showed that in Clarke's system connection cannot be distinguished from overlap, which was an early sign that the relation between the two levels is delicate. \citet{roeper} found axioms for a contact relation, together with a predicate of boundedness, that characterise the locally compact Hausdorff spaces.

The mature form of the theory is algebraic. A \emph{contact algebra} is a Boolean algebra with a relation $C$ satisfying a few natural axioms \citep{dimov}. The standard example is the algebra $\RO(X)$ of regular open subsets of a topological space, where two regions are in contact when their closures meet. The strongest representation results go back to a thesis of \citet{devries}, whose aims were purely mathematical. It establishes a duality between compact Hausdorff spaces and complete Boolean algebras with a suitable relation $\ll$ of non-tangential inclusion.

\subsection{Coverings: Grothendieck}

A sheaf on a topological space $X$ assigns to every open set $U$ a set $F(U)$, thought of as the functions or data of some kind defined on $U$, and to each inclusion $V\subseteq U$ a restriction map $F(U)\to F(V)$. The defining condition concerns coverings. Whenever $U=\bigcup_i U_i$, and elements $s_i\in F(U_i)$ agree on the intersections $U_i\cap U_j$, there must be exactly one $s\in F(U)$ that restricts to each $s_i$.

Points of $X$ do not appear in this definition. Nor, on reflection, do the open sets as \emph{sets}. All that matters is that they form a category (here a partial order), that one can restrict from one to another, and that certain families are designated as coverings. Grothendieck's axioms, given in the next section for the ordered case, isolate what is needed of that designation. The immediate application was étale cohomology. The Zariski open subsets of a variety are too few to support the cohomology Weil's conjectures call for, and Grothendieck's remedy was to allow a variety to be covered not only by its open subsets but by suitable varieties mapping \emph{to} it.

Two features of Grothendieck's approach will matter below. First, the topology is not itself the final object of interest. Very different sites may have equivalent categories of sheaves, and it is this category, the topos, that Grothendieck regarded as the space. Secondly, he was explicit about what the change meant. In \emph{Récoltes et semailles} he describes the topos as a metamorphosis of the notion of space, and traces it to the observation that what really counts in a topological space ``ce ne sont nullement ses `points'\,'' \citep{res}. What counts, he says, are the sheaves on it and the category they form.

\subsection{Between the two: locales}

Suppose one accepts that the open sets matter and the points do not, but retains the idea that the pieces of a space are ordered by inclusion. One is then led to study complete lattices satisfying
\[
a\wedge\bigvee_i b_i=\bigvee_i(a\wedge b_i).
\]
Such a lattice is a \emph{frame}. Every topology is a frame, and a map of spaces $X\to Y$ induces a frame homomorphism (a map preserving finite meets and arbitrary joins) in the opposite direction. A \emph{locale} is a frame regarded as a generalised space, and maps of locales are frame homomorphisms reversed. Johnstone's essay \citeyearpar{johnstone1983} tells the history and explains why anyone should care: several theorems whose classical versions need the axiom of choice hold for locales without it.

The title of the paper from which the modern theory is usually dated is ``Atomless parts of spaces'' \citep{isbell}. Its concerns are topological and not metaphysical, but the title could stand at the head of a paper on gunk. The parts in question are sublocales, and what Isbell exploited is that a space may have parts containing no points at all.

\section{Topologies on a partial order}\label{sec:poset}

\subsection{The axioms}

Let $P$ be a partially ordered set. Its elements will be called \emph{regions}, and $q\le p$ is read ``$q$ is a part of $p$''. Write $\dn p=\{q:q\le p\}$. A subset $U\subseteq P$ is a \emph{down-set} if it contains all parts of its members, and $\Dn(P)$ is the set of down-sets, ordered by inclusion. For $X\subseteq P$ let $\dn X=\bigcup_{x\in X}\dn x$.

A \emph{sieve} on $p$ is a down-set contained in $\dn p$. Any family $X$ of parts of $p$ generates the sieve $\dn X$, and passing from the family to the sieve loses nothing relevant, because if some parts jointly make up $p$ then so do they together with their own parts.

\begin{definition}\label{def:top}
A \emph{Grothendieck topology} $J$ on $P$ assigns to each $p$ a set $J(p)$ of sieves on $p$, the \emph{covering} sieves, so that
\begin{enumerate}[label=(T\arabic*)]
\item $\dn p\in J(p)$;
\item if $S\in J(p)$ and $q\le p$, then $S\cap\dn q\in J(q)$;
\item if $S\in J(p)$, and $R$ is a sieve on $p$ such that $R\cap\dn q\in J(q)$ for every $q\in S$, then $R\in J(p)$.
\end{enumerate}
The pair $(P,J)$ is a \emph{site}.
\end{definition}

Read mereologically, the axioms are hard to dispute. A region is made up by the totality of its parts. If a family makes up $p$, then the parts of members of the family that lie in $q$ make up $q$. And if a family makes up $p$, and each member of it is in turn made up by things in $R$, then $R$ makes up $p$. What the axioms do \emph{not} say is when a proper family of parts suffices. Figure \ref{fig:axioms} illustrates the second and third axioms. The smallest topology admits only the trivial covering $\dn p$, and the largest makes every sieve cover, even the empty one. Every serious theory lies between these extremes.

\begin{figure}[ht]\centering
\begin{tikzpicture}[every node/.style={font=\small},scale=0.95]
\begin{scope}
\foreach \a/\b/\c/\d in {0/0/1.75/1.3,1.25/0/3/1.3,0/0.9/1.75/2,1.25/0.9/3/2}
 \draw[ink,fill=ink,fill opacity=0.16] (\a,\b) rectangle (\c,\d);
\draw[very thick] (0,0) rectangle (3,2);
\node at (1.5,-0.35) {a covering of $p$};
\end{scope}
\begin{scope}[xshift=4.6cm]
\draw[gray!60] (0,0) rectangle (1.75,1.3) (1.25,0) rectangle (3,1.3) (0,0.9) rectangle (1.75,2) (1.25,0.9) rectangle (3,2);
\draw[gray] (0,0) rectangle (3,2);
\begin{scope}\clip (0.7,0.5) rectangle (2.4,1.6);
\fill[warn!18] (0,0) rectangle (3,2);
\draw[warn] (0,0) rectangle (1.75,1.3) (1.25,0) rectangle (3,1.3) (0,0.9) rectangle (1.75,2) (1.25,0.9) rectangle (3,2);\end{scope}
\draw[very thick,warn] (0.7,0.5) rectangle (2.4,1.6);
\node at (1.5,-0.35) {(T2) restricted to $q$};
\end{scope}
\begin{scope}[xshift=9.2cm]
\foreach \a/\b/\c/\d in {0/0/1.75/1.3,1.25/0/3/1.3,0/0.9/1.75/2,1.25/0.9/3/2}{
 \draw[ink,fill=ink,fill opacity=0.1] (\a,\b) rectangle (\c,\d);
 \draw[ink!70,densely dotted] ({(\a+\c)/2-0.1},\b) -- ({(\a+\c)/2-0.1},\d) ({(\a+\c)/2+0.1},\b) -- ({(\a+\c)/2+0.1},\d);}
\draw[very thick] (0,0) rectangle (3,2);
\node at (1.5,-0.35) {(T3) subdivided};
\end{scope}
\end{tikzpicture}
\caption{The axioms for a topology on regions. Left: four overlapping pieces cover $p$. Centre: the parts of those pieces that lie in $q$ cover $q$. Right: if each piece is covered in turn, here by two overlapping strips, then all the strips together cover $p$.}\label{fig:axioms}
\end{figure}

It follows from (T3) that a sieve containing a covering sieve covers, and from (T2) and (T3) that the intersection of two covering sieves covers.

\begin{example}\label{ex:open}
Let $P$ be the poset of non-empty open subsets of a topological space $X$, and let $S\in J(U)$ if $\bigcup S=U$. This is the \emph{open-cover} topology.
\end{example}

\begin{example}\label{ex:rational}
Let $P$ be the set of open intervals $(a,b)$ with rational end points $a<b$, ordered by inclusion, and let $S$ cover $(a,b)$ if every real number in $(a,b)$ belongs to a member of $S$. The mention of real numbers can be removed: this is the smallest topology for which $(a,b)$ is covered by $\{(a,d),(c,b)\}$ whenever $a<c<d<b$, and by the set of all $(c,d)$ with $a<c<d<b$. That the two descriptions agree is, in essence, the Heine--Borel theorem. The real line is thus presented by rational data and two rules about covering.
\end{example}

\subsection{Ideals, nuclei and locales}

\begin{definition}
A down-set $U$ is \emph{$J$-closed}, or a \emph{$J$-ideal}, if $p\in U$ whenever some $S\in J(p)$ satisfies $S\subseteq U$. The set of $J$-ideals is written $\Id_J(P)$.
\end{definition}

A $J$-ideal is a collection of regions closed under parts and under being made up. It is the point-free substitute for an arbitrary open set, specified by saying which basic regions lie within it.

A \emph{nucleus} on a frame $L$ is a map $j:L\to L$ with $a\le j(a)$, $j(j(a))=j(a)$ and $j(a\wedge b)=j(a)\wedge j(b)$. The fixed points of a nucleus form a frame, and nuclei on $L$ correspond to the \emph{sublocales} of $L$, that is, to its point-free subspaces \citep{johnstone1982}.

\begin{theorem}\label{thm:nuclei}
Grothendieck topologies on a poset $P$ correspond bijectively to nuclei on the frame $\Dn(P)$. The topology $J$ corresponds to
\[
j_J(U)=\{p: U\cap\dn p\in J(p)\},
\]
and the nucleus $j$ to $J_j(p)=\{S\text{ a sieve on }p: p\in j(S)\}$. The fixed points of $j_J$ are the $J$-ideals, so $\Id_J(P)$ is a frame.
\end{theorem}
\begin{proof}
Let $J$ be a topology and $j=j_J$. Axiom (T2) makes $j(U)$ a down-set, and (T1) gives $U\subseteq j(U)$. If $p\in j(j(U))$, then $S=j(U)\cap\dn p$ covers $p$ and $U\cap\dn q\in J(q)$ for each $q\in S$, so $U\cap\dn p\in J(p)$ by (T3). Hence $j$ is idempotent. It preserves binary intersections because intersections of covering sieves cover and larger sieves cover. The fixed points are the $J$-ideals: if $U$ is a $J$-ideal and $U\cap\dn p$ covers $p$, then $p\in U$, and the converse is as easy.

Conversely let $j$ be a nucleus. (T1) holds since $p\in\dn p\subseteq j(\dn p)$. If $p\in j(S)$ and $q\le p$, then $q\in j(S)\cap j(\dn q)=j(S\cap\dn q)$, which is (T2). If $p\in j(S)$ and $q\in j(R\cap \dn q)$ for all $q\in S$, then $S\subseteq j(R)$, so $p\in j(S)\subseteq j(j(R))=j(R)$, which is (T3). Finally, the two passages are mutually inverse, because $p\in j(U\cap\dn p)=j(U)\cap j(\dn p)$ if and only if $p\in j(U)$.
\end{proof}

The theorem gives the notion of topology a geometrical reading. The poset $P$ by itself, with only trivial coverings, determines the locale whose frame is $\Dn(P)$. Every other topology on $P$ carves out a subspace of this one. \emph{To choose a notion of covering is to choose a space among the subspaces of a single large space generated by the regions.}

Conversely every locale arises in this way. Given a frame $L$, let $S$ cover $a$ when $\bigvee S=a$. This is a topology by the infinite distributive law, and an ideal $U$ for it is determined by $\bigvee U$, which belongs to $U$ because $U$ covers it. So the ideals are the sets $\dn a$, and they form a copy of $L$. Sites on posets and locales are therefore two presentations of the same thing, one economical and flexible, the other canonical. Similar presentations are the starting point of formal topology \citep{sambin,coquand}.

\subsection{Sheaves and subcanonical topologies}

A sheaf on $(P,J)$ is defined as for a topological space, with $J$ supplying the coverings, and $\Sh(P,J)$ denotes the category of sheaves. The $J$-ideals can be recovered from it, since they correspond to the subobjects of the terminal sheaf. To see this, note that a subfunctor of the constant one-element presheaf is just a down-set $U$, and the sheaf condition for it says that $p\in U$ whenever $U$ contains a covering sieve of $p$. One has moreover an equivalence \citep[Ch.~IX]{maclane}
\begin{equation}\label{eq:localic}
\Sh(P,J)\simeq\Sh(\Id_J(P)).
\end{equation}
The toposes obtained from posets are thus exactly the sheaf toposes of locales, and are called \emph{localic}.

A region $q$ determines the presheaf that has one element at $p$ if $p\le q$ and none otherwise. When all these presheaves are sheaves, $J$ is called \emph{subcanonical}. For posets the condition is that every $\dn q$ be a $J$-ideal, that is:
\begin{equation}\label{eq:subcan}
\text{if some family of parts of $q$ covers $p$, then $p$ is a part of $q$.}
\end{equation}
In a subcanonical site the regions one started with survive as themselves in the resulting space, and distinct regions remain distinct. In a site that is not subcanonical the notion of covering identifies regions, or enlarges them. Subcanonicity is usually treated as a technical convenience. We shall see that for mereology it is an axiom philosophers have argued about for decades.

\subsection{Different regions, same space}

Let $Q\subseteq P$, and suppose that every $p\in P$ is covered by the sieve generated by those members of $Q$ that are parts of it. Then $J$ restricts to a topology $J_Q$ on $Q$, and
\begin{equation}\label{eq:comparison}
\Sh(P,J)\simeq\Sh(Q,J_Q).
\end{equation}
This is the ordered case of the Comparison Lemma \citep[III]{sga4}. The open subsets of the plane, the open discs, the discs with rational centres and radii, and the open rectangles all present the same locale.

The point bears on an old embarrassment. Any region-based geometry has to say which regions there are. Whitehead's later construction singles out a class of \emph{ovals}, Tarski's begins with \emph{spheres}, and others use polygons or all regular open sets. The question of which class is right can look arbitrary, or can look like a substantive question of ontology. On the present view the class of regions is something like a choice of coordinates. What is invariant is the topos. But the invariance holds only if the \emph{coverings} are carried along, which is a first indication that they are not a mere supplement to the regions.
\section{Mereology is the dense topology}\label{sec:mereology}

\subsection{Classical mereology}

Let $P$ be a poset whose elements are thought of as non-null regions, so that no assumption is made of a least element. Two regions \emph{overlap}, $p\circ q$, if they have a common part, and are \emph{disjoint} otherwise. The two characteristic principles of classical mereology, in one common formulation \citep{varzi,hovda}, are these.

\begin{description}
\item[Strong Supplementation.] If $p\not\le q$, then some part of $p$ is disjoint from $q$.
\item[Unrestricted Fusion.] Every non-empty $X\subseteq P$ has a \emph{fusion}, that is, a $z$ such that for all $w$: $w\circ z$ if and only if $w\circ x$ for some $x\in X$.
\end{description}

Strong Supplementation is a principle about remainders. If $p$ is not included in $q$, there must be something of $p$ left over outside $q$. It implies that regions overlapping the same things are identical, so that fusions are unique. Tarski's theorem, whose standard formulation is that the models of classical mereology are the complete Boolean algebras with the zero element removed, is the basic structural result \citep{tarski1935,varzi}.\footnote{I follow custom in attaching Tarski's name to the theorem. According to \citet[Section~4.4]{varzi}, the result can be traced to a footnote in \citet{tarski1935}, and the first proof is due to \citet{grzegorczyk1955}.}

\subsection{The dense topology}

\begin{definition}
A sieve $S$ on $p$ is \emph{dense below $p$} if every part of $p$ has a part belonging to $S$. The \emph{dense topology} $\Jd$ on $P$ is given by $\Jd(p)=\{S:S\text{ is dense below }p\}$.
\end{definition}

The verification of (T1)--(T3) is immediate. Set theorists know the definition from forcing, and topos theorists know it as the double-negation topology. The reason for the second name is that in the frame $\Dn(P)$ the pseudocomplement of $U$ is $\neg U=\{p:\dn p\cap U=\emptyset\}$, the set of regions disjoint from everything in $U$, and so
\[
\nn U=\{p:\text{every part of $p$ has a part in $U$}\}.
\]
This is the nucleus corresponding to $\Jd$ under Theorem \ref{thm:nuclei}. The fixed points of double negation in any frame form a complete Boolean algebra, so $B(P):=\Id_{\Jd}(P)$ is a complete Boolean algebra.

The definition says that a family of parts makes up $p$ when nothing in $p$ escapes the family altogether. This is the most liberal notion possible if one insists that no region is made up of nothing.

\begin{proposition}\label{prop:largest}
$\Jd$ is the largest Grothendieck topology on $P$ for which no region is covered by the empty sieve.
\end{proposition}
\begin{proof}
No region is covered by $\emptyset$ in $\Jd$, since every region is a part of itself. Let $J$ have the same property and let $S\in J(p)$. If $q\le p$, then $S\cap\dn q\in J(q)$ by (T2), so $S\cap\dn q\neq\emptyset$, and $q$ has a part in $S$. Hence $S\in\Jd(p)$.
\end{proof}

\subsection{Strong Supplementation as subcanonicity}

\begin{theorem}\label{thm:ssp}
A poset satisfies Strong Supplementation if and only if its dense topology is subcanonical.
\end{theorem}
\begin{proof}
By definition, $p\in\nn(\dn q)$ if and only if every part of $p$ has a part that is a part of $q$, which is to say that every part of $p$ overlaps $q$. So $\nn(\dn q)=\dn q$ for all $q$ if and only if, for all $p$ and $q$, whenever every part of $p$ overlaps $q$, $p\le q$. This is the contrapositive of Strong Supplementation.
\end{proof}

The proof is a line long because the two conditions, though they come from literatures with no contact, say the same thing. Posets with the property are called \emph{separative} in set theory. When it holds, $q\mapsto\dn q$ embeds $P$ in $B(P)$ as a dense subset, and $B(P)$ is the Boolean completion of $P$.

What does the identification teach? Strong Supplementation is often defended as part of the meaning of ``part'', or attacked by means of examples such as the statue and the clay. The theorem suggests a different description. It is a condition of fit between two things: a stock of regions, and the most liberal notion of composition. If one composes liberally, then regions that differ only in ways the liberal notion cannot detect will be identified, and Strong Supplementation says there are none such. A theorist who rejects the principle need not have a deviant concept of parthood. She may have a less liberal concept of composition.

\subsection{Fusion as covering}

\begin{theorem}\label{thm:fusion}
Let $P$ satisfy Strong Supplementation, and let $X\subseteq P$ be non-empty.
\begin{enumerate}[label=(\alph*)]
\item A region $z$ is a fusion of $X$ if and only if every member of $X$ is a part of $z$ and the sieve $\dn X$ covers $z$ in the dense topology.
\item $P$ is a model of classical mereology if and only if every non-empty $\Jd$-ideal is of the form $\dn z$. In that case $z\mapsto\dn z$ is an isomorphism from $P$ onto $B(P)$ with its zero removed.
\end{enumerate}
\end{theorem}
\begin{proof}
We first show that $z$ is a fusion of $X$ if and only if
\begin{equation}\label{eq:fus}
\nn(\dn X)=\dn z .
\end{equation}
Suppose $z$ is a fusion. By Theorem \ref{thm:ssp}, $p\le z$ holds if and only if every part $q$ of $p$ overlaps $z$, that is, overlaps some $x\in X$. The last condition says that $p\in\nn(\dn X)$. Conversely assume \eqref{eq:fus}. If $w\circ x$ with $x\in X$, then a common part of $w$ and $x$ is in $\dn X\subseteq\dn z$, so $w\circ z$. If $w\circ z$, take $r\le w,z$. Then $r\in\nn(\dn X)$, so some part of $r$ is a part of some $x\in X$, whence $w\circ x$.

(a) If \eqref{eq:fus} holds, then $\dn X\subseteq\dn z$ and $z\in\nn(\dn X)$, so $\dn X$ is a sieve on $z$ that covers it. If conversely $\dn X\subseteq\dn z$ and $z\in\nn(\dn X)$, then $\dn z\subseteq\nn(\dn X)\subseteq\nn(\dn z)=\dn z$, using Strong Supplementation in the last step.

(b) If fusions exist and $U$ is a non-empty $\Jd$-ideal, then $U=\nn U=\dn z$ for $z$ a fusion of $U$, by \eqref{eq:fus}. If every non-empty ideal is principal, then for non-empty $X$ the ideal $\nn(\dn X)$ is some $\dn z$, and $z$ is a fusion of $X$. The final claim is then clear, since $z\mapsto\dn z$ is an order embedding.
\end{proof}

Tarski's theorem follows, since $B(P)$ is a complete Boolean algebra, and conversely the non-zero elements of any complete Boolean algebra $B$ satisfy both principles. For such a $B$, writing $B^+$ for its non-zero elements, we also have $\Id_{\Jd}(B^+)\cong B$, and therefore
\begin{equation}\label{eq:mer}
\Sh(B^+,\Jd)\simeq\Sh(B).
\end{equation}
So \emph{classical mereology is the theory of posets of regions that are complete for the dense topology}. Its two characteristic axioms say that the regions are faithfully represented as closed ideals, and that there are no other closed ideals except the empty one.

Part (a) may be compared with the suggestion of \citet{protin} that a covering sieve is a kind of fusion. For general topologies this is a useful heuristic. For the dense topology on a supplemented poset it is a theorem, and ``covers'' means exactly what mereologists have always meant by ``fuses''.

\subsection{Gunk is pointlessness, for mereology}

A \emph{point} of a locale with frame $L$ is a frame homomorphism $L\to\{0,1\}$, or equivalently a \emph{completely prime} filter in $L$: a proper filter $F$ such that if $\bigvee_i a_i\in F$ then some $a_i\in F$. The idea is that $F$ consists of the open regions in which the point lies.

A mereology is \emph{atomless}, or \emph{gunky}, if every region has a proper part.

\begin{proposition}\label{prop:gunk}
Let $P$ satisfy Strong Supplementation. The points of the locale $B(P)$ correspond to the atoms of $P$. In particular, $\Sh(P,\Jd)$ has no points if and only if $P$ is atomless.
\end{proposition}
\begin{proof}
Let $F$ be a completely prime filter in a complete Boolean algebra $B$, and let $a=\bigwedge F$. Since $a\vee\neg a=1$, one of $a$, $\neg a$ is in $F$. If $\neg a=\bigvee_{x\in F}\neg x$ were in $F$, then $\neg x$ would be in $F$ for some $x\in F$, which is impossible. So $a\in F$ and $F=\up a$. If $0<b<a$, then $b\in F$ or $a\wedge\neg b\in F$, contradicting the minimality of $a$. So $a$ is an atom. Conversely, an atom generates a completely prime filter. Finally, $P$ is dense in $B(P)$, so the atoms of $B(P)$ are the $\dn p$ with $p$ an atom of $P$.
\end{proof}

The metaphysician's gunk and the topologist's pointless space are thus one and the same thing \emph{as far as the dense topology is concerned}. The proviso matters. Consider the non-empty open subsets of $\R$. They are atomless as a poset, since every non-empty open set has a proper non-empty open subset. With the dense topology they yield a space with no points. With the open-cover topology they yield the real line, with all its points. ``Every region has a proper part'' is a statement about regions, and ``there are no points'' is a statement about a space. The first implies the second only given a view about covering.

\subsection{What the dense topology forgets}

In the algebra $\RO(\R)$ the fusion of the intervals $(0,1)$ and $(1,2)$ is $(0,2)$, since every open interval inside $(0,2)$ overlaps one of them. In the dense topology they cover $(0,2)$, and the number $1$ has vanished. The intervals $(0,1)$ and $(1,2)$, which touch, are related to their fusion precisely as $(0,1)$ and $(3,4)$, which do not, are related to theirs.

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=1.35,every node/.style={font=\small}]
\draw[gray] (-0.3,0)--(4.4,0);
\draw[line width=3pt,ink] (0.04,0)--(0.96,0);\draw[line width=3pt,ink!50] (1.04,0)--(1.96,0);
\foreach \x in {0,1,2}{\draw[fill=white] (\x,0) circle (1.4pt);\node[below=3pt] at (\x,0){$\x$};}
\node[right] at (4.6,0) {in contact: fusion $(0,2)$};
\begin{scope}[yshift=-1.15cm]
\draw[gray] (-0.3,0)--(4.4,0);
\draw[line width=3pt,ink] (0.04,0)--(0.96,0);\draw[line width=3pt,ink!50] (3.04,0)--(3.96,0);
\foreach \x in {0,1,3,4}{\draw[fill=white] (\x,0) circle (1.4pt);\node[below=3pt] at (\x,0){$\x$};}
\node[right] at (4.6,0) {apart: fusion $(0,1)\cup(3,4)$};
\end{scope}
\end{tikzpicture}
\caption{In both cases the two pieces are disjoint and cover their fusion in the dense topology. Parthood alone does not distinguish them.}\label{fig:touch}
\end{figure}

This is the algebraic face of the inadequacy that led from Whitehead's first theory to his second. It is quite general. If $B$ is a complete Boolean algebra, any two pairs of disjoint non-zero elements that generate isomorphic situations in $B$ are mereologically indiscernible, and in the atomless case automorphisms are plentiful. Nothing in the order can record which pieces are neighbours. To get space, something must be added. The orthodox addition is a new relation. The next section shows that it can equally be seen as a new, more demanding notion of covering, under which $(0,1)$ and $(1,2)$ do \emph{not} suffice to make up $(0,2)$.

\section{Contact as a more demanding notion of covering}\label{sec:contact}

\subsection{Contact and non-tangential inclusion}

Let $B$ be a Boolean algebra. A contact relation $C$ on $B$ can be replaced by the relation
\[
a\ll b\quad\text{iff}\quad\text{not }C(a,\neg b),
\]
read ``$a$ is non-tangentially included in $b$'' or ``$a$ is well inside $b$''. In $\RO(X)$ it means that the closure of $a$ is contained in $b$, for $X$ compact Hausdorff. The relation will be assumed to satisfy
\begin{enumerate}[label=(C\arabic*)]
\item $0\ll0$ and $1\ll1$;
\item $a\ll b$ implies $a\le b$;
\item $a\le b\ll c\le d$ implies $a\ll d$;
\item $a\ll c$ and $b\ll c$ imply $a\vee b\ll c$;
\item $a\ll b$ and $a\ll c$ imply $a\ll b\wedge c$;
\item $a\ll b$ implies $\neg b\ll\neg a$;
\item $a\ll b$ implies $a\ll c\ll b$ for some $c$.
\end{enumerate}
Conditions (C1)--(C6) restate the usual axioms for contact: symmetry of $C$, for instance, is (C6). Condition (C7) is \emph{interpolation}. A further condition is
\begin{enumerate}[label=(E)]
\item if $a\neq0$, there is $b\neq0$ with $b\ll a$.
\end{enumerate}
In terms of contact, (E) says that every region other than $1$ fails to be in contact with some non-zero region, and it is equivalent to the \emph{extensionality} of contact: regions in contact with exactly the same regions are identical. A complete Boolean algebra satisfying all of these is a \emph{de Vries algebra} \citep{devries,bezhanishviliharding}. Whitehead's assumption that every region includes others points in the same direction.

\subsection{The contact topology}

Write $\way a=\{b:b\ll a\}$. A \emph{round ideal} is a non-empty $I\subseteq B$, closed under parts and binary joins, such that every $a\in I$ has some $b\in I$ with $a\ll b$. By (C7) each $\way a$ is a round ideal. Let $\RI(B)$ be the set of round ideals. For a down-set $S$ let
\[
I(S)=\{b: b\le s_1'\vee\dots\vee s_n'\ \text{for some } s_i'\ll s_i\in S,\ n\ge0\},
\]
the round ideal generated by the $\way s$, $s\in S$. (With $n=0$ this gives $0\in I(S)$.)

\begin{definition}
The \emph{contact topology} $\Jc$ on $B$ is given by: $S$ covers $a$ if and only if $\way a\subseteq I(S)$.
\end{definition}

In words: $S$ covers $a$ when everything well inside $a$ is included in a finite union of things well inside members of $S$. In the example of Figure \ref{fig:touch}, taken in $\RO([0,3])$, the interval $(\frac12,\frac32)$ is well inside $(0,2)$. A region well inside $(0,1)$ must stay away from $1$, and so must a region well inside $(1,2)$. So no finite union of such regions includes $(\frac12,\frac32)$, and the two intervals do not cover their fusion. They fail to do so because of what happens at the place where they touch, although no point has been mentioned. Figure \ref{fig:gap} shows the gap.

\begin{figure}[ht]\centering
\begin{tikzpicture}[xscale=4,every node/.style={font=\small}]
\draw[gray] (-0.1,0)--(2.1,0);
\foreach \x/\l in {0/0,0.5/{\frac12},1/1,1.5/{\frac32},2/2}{\draw (\x,0.07)--(\x,-0.07);\node[below] at (\x,-0.08) {$\l$};}
\draw[line width=3.5pt,ink!30] (0.012,1.5)--(0.988,1.5);\draw[line width=3.5pt,ink!30] (1.012,1.5)--(1.988,1.5);
\node[left] at (-0.12,1.5) {the two pieces};
\draw[line width=3.5pt,ink] (0.07,1.0)--(0.91,1.0);\draw[line width=3.5pt,ink] (1.09,1.0)--(1.93,1.0);
\node[left] at (-0.12,1.0) {regions well inside them};
\draw[line width=3.5pt,warn] (0.5,0.5)--(1.5,0.5);
\node[left] at (-0.12,0.5) {$(\frac12,\frac32)\ll(0,2)$};
\fill[warn,opacity=0.13] (0.91,0) rectangle (1.09,1.8);
\node[warn,above] at (1,1.8) {never reached};
\end{tikzpicture}
\caption{Why $(0,1)$ and $(1,2)$ do not cover $(0,2)$ in the contact topology. Regions well inside the two pieces may come as close to $1$ as we like, but finitely many of them always leave a gap, and $(\frac12,\frac32)$ runs across it.}\label{fig:gap}
\end{figure}

\begin{theorem}\label{thm:contact}
Let $B$ satisfy \textup{(C1)--(C7)}. Then $\Jc$ is a Grothendieck topology on $B$, and $\Id_{\Jc}(B)$ is isomorphic to $\RI(B)$, which is a compact regular frame.
\end{theorem}
\begin{proof}
\emph{Round ideals form a frame.} The join of a family of round ideals is the ideal it generates, which is round by (C3) and (C4). The intersection of two is round by (C3) and (C5). For distributivity, let $x\in I\cap\bigvee_kI_k$. Then $x\le x_1\vee\dots\vee x_n$ with each $x_i$ in some $I_{k_i}$, and $x$ is the join of the $x\wedge x_i\in I\cap I_{k_i}$.

\emph{The map $S\mapsto I(S)=\bigvee_{s\in S}\way s$ from $\Dn(B)$ to $\RI(B)$ is a surjective frame homomorphism.} It clearly preserves joins. It preserves the top element, since $\way1=B$ by (C1) and (C3). For binary meets, (C3) and (C5) give $\way s\cap\way t=\way(s\wedge t)$, so by distributivity
\[
I(S)\cap I(T)=\bigvee_{s\in S,\,t\in T}\way(s\wedge t)\subseteq I(S\cap T),
\]
because $s\wedge t\in S\cap T$. It is surjective, since $I=\bigvee_{a\in I}\way a$ when $I$ is round.

A surjective frame homomorphism $h$ determines a nucleus $j=h_*h$, where $h_*$ is the right adjoint of $h$, and the frame of its fixed points is isomorphic to the codomain. Here $h_*(I)=\{a:\way a\subseteq I\}$, so $j(S)=\{a:\way a\subseteq I(S)\}$. By Theorem \ref{thm:nuclei} the topology corresponding to this nucleus is the one for which a sieve $S$ on $a$ covers when $a\in j(S)$, that is, when $\way a\subseteq I(S)$. This is $\Jc$.

\emph{Compactness.} If $B=\bigvee_kI_k$, then $1$ is below a finite join of elements of the $I_k$, so finitely many $I_k$ suffice.

\emph{Regularity.} It is enough to show that if $a\ll b$ then $\way a$ is well inside $\way b$ in the sense of frames, that is, there is $K$ with $K\cap\way a=\{0\}$ and $K\vee\way b=B$. Take $K=\way\neg a$. The first condition is clear. For the second, interpolate $a\ll d\ll b$. Then $\neg d\ll\neg a$ by (C6), so $\neg d\in K$ and $d\in\way b$, and $\neg d\vee d=1$.
\end{proof}

Compact regular frames are, by a theorem of Isbell that uses the axiom of choice, exactly the frames of open sets of compact Hausdorff spaces \citep{isbell,johnstone1982}. Combined with this, Theorem \ref{thm:contact} says that the contact topology on $B$ presents a compact Hausdorff space. That round ideals of a de Vries algebra form a compact regular frame, and that this yields an equivalence of categories, is known \citep{bezhanishvili,bezhanishviliharding}. The aim here has been to exhibit the construction as an instance of Grothendieck's: \emph{contact enters the theory of space as a notion of covering}. \citet{mormann}, the closest predecessor in the Whiteheadian literature, uses ideals and continuous lattices to a similar end, but without coverings or sites.

\subsection{Extensionality as subcanonicity}

The parallel with Section \ref{sec:mereology} can be pressed further.

\begin{proposition}\label{prop:ext}
Let $B$ satisfy \textup{(C1)--(C7)}. The contact topology is subcanonical if and only if \textup{(E)} holds.
\end{proposition}
\begin{proof}
The closure of $\dn a$ is $\{c:\way c\subseteq I(\dn a)\}$, and $I(\dn a)=\way a$. So $\Jc$ is subcanonical if and only if $\way c\subseteq\way a$ implies $c\le a$. Assume (E) and suppose $\way c\subseteq\way a$ but $c\not\le a$. Then $c\wedge\neg a\ne0$, so there is $d\neq0$ with $d\ll c\wedge\neg a$. Now $d\in\way c\subseteq\way a$, so $d\le a\wedge\neg a=0$, a contradiction. Conversely, if (E) fails at $c\ne0$, then $\way c=\{0\}=\way0$ although $c\not\le0$.
\end{proof}

So Strong Supplementation and the extensionality of contact, which play corresponding roles in mereology and mereotopology, are the same condition applied to two topologies. Each says that the regions we began with are faithfully represented in the space we have built.

\subsection{Mereology as the smallest dense part}

What is the relation between the space presented by contact and the mereology of the regions themselves? In any locale there is a smallest dense sublocale, obtained from the double-negation nucleus on its frame. This is a peculiarity of the point-free setting, for in $\R$ the rationals and the irrationals are dense subspaces with no point in common. The next result identifies it.

\begin{theorem}\label{thm:booleanisation}
Let $B$ be a de Vries algebra. The smallest dense sublocale of the space presented by $(B,\Jc)$ is the locale with frame $B$, that is, the one presented by $(B^+,\Jd)$.
\end{theorem}
\begin{proof}
Let $I$ be a round ideal and $c=\bigvee I$. A round ideal $K$ satisfies $K\cap I=\{0\}$ if and only if $x\wedge y=0$ for all $x\in K$, $y\in I$, that is, $K\subseteq\dn\neg c$. Since $K$ is round, this is equivalent to $K\subseteq\way\neg c$. So the pseudocomplement of $I$ is $\way\neg c$. By (E), $\bigvee\way d=d$ for all $d$: otherwise $d\wedge\neg\bigvee\way d$ would be non-zero, and would have a non-zero $e$ well inside it, so that $e\in\way d$ and $e$ is disjoint from $\bigvee\way d$. Hence $\nn I=\way\bigvee I$. The $\nn$-fixed round ideals are therefore the $\way d$, and $d\mapsto\way d$ is an order isomorphism from $B$ onto them. The last clause is \eqref{eq:mer}.
\end{proof}

We may picture the situation as follows, for $B=\RO(X)$ with $X$ compact Hausdorff.
\[
\begin{tikzcd}[column sep=large]
\Sh(\RO(X)^+,\Jd) \arrow[r,hook,"\text{dense}"] & \Sh(\RO(X),\Jc)\simeq\Sh(X)
\end{tikzcd}
\]
On the left is the mereology of $X$, on the right its topology. The mereology is inside the space, as the part that remains when everything negligible has been discarded, and the points are negligible unless they are isolated. It is common to speak of topology as something \emph{added} to mereology. From the present standpoint it is at least as natural to say that mereology is what is left when contact is \emph{forgotten}. Passing to the dense topology means admitting more coverings, and to admit more coverings is to pass to a smaller subspace.

\subsection{When contact is overlap}

As a further illustration, suppose contact is taken to be mere overlap. Then $a\ll b$ is just $a\le b$, conditions (C1)--(C7) and (E) hold trivially, and all ideals are round. A sieve $S$ covers $a$ in the contact topology if and only if $a$ is below a \emph{finite} join of members of $S$. The space presented is the Stone space of $B$.

So even with no information beyond parthood, there are two natural topologies on a complete Boolean algebra, one using arbitrary fusions and the other only finite ones. If $B$ is atomless, the first gives a space with no points, and the second a space with a great many (granted the ultrafilter theorem). A theorist who believes in regions, parts and fusions, and in nothing else, has still not said which of these is her space. This gives a new perspective on the finding of \citet{biacino1991} that connection collapses into overlap in Clarke's system. The collapse does not make space disappear, but what remains is a totally disconnected space of ultrafilters, far from what Whitehead wanted.

\begin{table}[ht]\centering\small
\begin{tabular}{@{}>{\raggedright}p{3.5cm}>{\raggedright}p{4.9cm}>{\raggedright\arraybackslash}p{5.4cm}@{}}
\toprule
\textbf{Region-based notion}&\textbf{Site-theoretic notion}&\textbf{Where}\\\midrule
Parthood&Order of the underlying poset&Section \ref{sec:poset}\\
Fusion&Covering, dense topology&Theorem \ref{thm:fusion}\\
Strong Supplementation&Dense topology is subcanonical&Theorem \ref{thm:ssp}\\
Unrestricted Fusion&Every non-empty closed ideal is principal&Theorem \ref{thm:fusion}\\
Gunk (atomlessness)&No points, dense topology&Proposition \ref{prop:gunk}\\
Contact&Covering, contact topology&Theorem \ref{thm:contact}\\
Extensionality of contact&Contact topology is subcanonical&Proposition \ref{prop:ext}\\
Forgetting contact&Smallest dense sublocale&Theorem \ref{thm:booleanisation}\\
Points as ideal limits&Filters meeting every covering&Theorem \ref{thm:points}\\
Choice of basic regions&Choice of site for one topos&Equation \eqref{eq:comparison}\\\bottomrule
\end{tabular}
\caption{A dictionary between the two traditions.}\label{tab:dict}
\end{table}
\section{Recovering points}\label{sec:points}

\subsection{Points of a site}

In topos theory a point of a topos $\mathcal E$ is a geometric morphism $\Set\to\mathcal E$. For a site on a poset this unwinds to something concrete \citep[Ch.~VII]{maclane}: a point of $(P,J)$ is a subset $F\subseteq P$ that is
\begin{enumerate}[label=(P\arabic*)]
\item non-empty, closed upwards, and such that any two members have a common part in $F$; and
\item such that if $p\in F$ and $S\in J(p)$, then $F\cap S\neq\emptyset$.
\end{enumerate}
The first condition concerns the regions alone. It says that $F$ is a consistent and coherent body of approximate locations. The second refers to the topology: if you are in $p$, and $S$ covers $p$, then you are somewhere in $S$. \emph{Points exist relative to a notion of covering.} The more coverings there are, the harder it is to be a point. This explains why the dense topology, which has the most coverings, tends to have the fewest points.

\subsection{Points of the contact topology}

A \emph{round filter} in $B$ is a proper filter $F$ in which every $a\in F$ has some $b\in F$ with $b\ll a$. In the theory of de Vries algebras the points of the dual space are the maximal round filters.

\begin{theorem}\label{thm:points}
Let $B$ satisfy \textup{(C1)--(C7)}. The points of the site $(B,\Jc)$ are exactly the maximal round filters.
\end{theorem}
\begin{proof}
Let $F$ satisfy (P1) and (P2). Since $B$ has meets, $F$ is a filter. It is proper, because the empty sieve covers $0$. It is round, because $\way a$ covers $a$: by interpolation $I(\way a)=\way a$. To see that it is maximal, let $G\supseteq F$ be a round filter and $g\in G$. Choose $h\in G$ with $h\ll g$, and interpolate $h\ll k\ll g$. Then $k\ll g$ and $\neg k\ll\neg h$, so $1=k\vee\neg k$ belongs to $I(\dn\{g,\neg h\})$, and $\dn\{g,\neg h\}$ covers $1$. As $1\in F$, either $g\in F$ or $\neg h\in F$. The latter would put both $h$ and $\neg h$ in $G$. So $g\in F$, and $F=G$.

Conversely let $F$ be a maximal round filter. We need:
\begin{equation}\label{eq:prime}
\text{if }x\ll y,\text{ then }y\in F\text{ or }\neg x\in F.
\end{equation}
Consider $G=\{z:z\ge f\wedge t\text{ for some }f\in F\text{ and some }t\text{ with }x\ll t\}$. It is a filter, contains $F$ and $y$, and is round by (C5) and (C7). If it is proper, then $G=F$ by maximality and $y\in F$. Otherwise $f\wedge t=0$ for some such $f$ and $t$, so $f\le\neg t\ll\neg x$ and $\neg x\in F$.

Now let $a\in F$ and let $S$ cover $a$. Choose $b\in F$ with $b\ll a$. Then $b\le s_1'\vee\dots\vee s_n'$ with $s_i'\ll s_i\in S$. If no $s_i$ were in $F$, then by \eqref{eq:prime} every $\neg s_i'$ would be, and so would $b\wedge\neg s_1'\wedge\dots\wedge\neg s_n'=0$. So some $s_i\in F$, and (P2) holds.
\end{proof}

De Vries's points were defined in the 1960s without topos theory, and the general notion of a point of a site without contact algebras. That they coincide is evidence that the contact topology is the right one.

\subsection{Whitehead's points}

An \emph{abstractive set}, in the sense of \emph{Process and Reality}, is a set $A$ of regions such that (i) of any two distinct members one is non-tangentially included in the other, and (ii) no region is included in every member. One abstractive set \emph{covers} another, in Whitehead's own quite different use of the word, if every member of the first includes some member of the second. Sets that cover each other are equivalent, the equivalence classes are \emph{geometrical elements}, and a \emph{point} is a geometrical element that is minimal, in the sense that every abstractive set it covers is equivalent to it.\footnote{Whitehead's text raises interpretative difficulties that are passed over here. \citet{biacino1996} and \citet{gruszczynski} give careful reconstructions, which differ in detail.}

To compare this with Theorem \ref{thm:points}, let $B$ satisfy (C1)--(C7), let the regions be the non-zero elements of $B$, and assign to an abstractive set $A$ the filter $F_A=\{b: b\ge a\text{ for some }a\in A\}$.

\begin{proposition}\label{prop:whitehead}
$F_A$ is a round filter, and $A$ covers $A'$ in Whitehead's sense if and only if $F_A\subseteq F_{A'}$. Hence geometrical elements correspond to the round filters that are generated by a $\ll$-chain and have no non-zero lower bound, and Whitehead's points to the maximal ones among these.
\end{proposition}
\begin{proof}
$F_A$ is a proper filter because $A$ is a chain of non-zero elements. By (ii) $A$ has no least member, so each $a\in A$ has some $a'\in A$ with $a'\ne a$ and $a'\le a$. By (i) $a'\ll a$ or $a\ll a'$, and in the second case $a\le a'\le a$, which is excluded. So $F_A$ is round. The rest is immediate from the definitions.
\end{proof}

Whitehead and Grothendieck therefore agree about a great deal. Both identify a point with a coherent system of regions closing in on it, and both characterise points among such systems by an extremal condition. The differences are two. Whitehead excludes systems converging to an atomic region, which is unimportant, since he believed in no such regions. The substantial difference is that he requires the system to be generated by a \emph{linear} sequence of regions, whereas (P1) requires only that it be directed. Linearity reflects the picture of a single observer zooming in. For familiar spaces it is harmless.

\begin{proposition}\label{prop:agree}
Let $X$ be a compact Hausdorff space that is first countable and has no isolated points. In $\RO(X)$, Whitehead's points coincide with the points of the contact topology, and both correspond to the points of $X$.
\end{proposition}
\begin{proof}
By de Vries duality the maximal round filters are the sets $F_x=\{U\in\RO(X):x\in U\}$. Using first countability and regularity, choose regular open neighbourhoods $U_1\gg U_2\gg\cdots$ of $x$ forming a base at $x$. They generate $F_x$. Since $x$ is not isolated, no non-empty regular open set is included in all of them, and so, after repetitions are removed, they form an abstractive set. As $F_x$ is maximal among all round filters, it is a point in Whitehead's sense. Conversely, let $A$ represent a Whitehead point. By Zorn's lemma $F_A\subseteq F_x$ for some $x$. Since $F_x$ comes from an abstractive set, maximality gives $F_A=F_x$.
\end{proof}

\citet{gruszczynski} obtains finer results, for instance identifying conditions under which Whitehead's points agree with those of \citet{grzegorczyk}. Without countability, however, linearity can be fatal.

\begin{proposition}\label{prop:cube}
Let $X=[0,1]^{\omega_1}$. In $\RO(X)$ there are abstractive sets, but no points in Whitehead's sense. The contact topology on $\RO(X)$ has all the points of $X$ as its points.
\end{proposition}
\begin{proof}
The last statement is de Vries duality again. For abstractive sets, take $V_n=\pi_0^{-1}\bigl((\tfrac12-\tfrac1n,\tfrac12+\tfrac1n)\bigr)$ for $n\ge3$, where $\pi_i$ is the $i$th projection.

Now let $A$ be any abstractive set. We construct another that $A$ covers but that does not cover $A$, so that $A$ is not minimal.

\emph{Step 1. Going down in $A$.} Let $U\in A$. By (ii), $U$ is not included in every member of $A$, so there is $V\in A$ with $U\not\subseteq V$, and (i) gives $V\ll U$. Since any two members of $A$ are comparable, it follows that for all $U,V\in A$ there is $W\in A$ with $W\ll U$ and $W\ll V$.

\emph{Step 2. A sequence suffices.} The space $X$ has a countable dense subset $D$. To see this, fix an injection of $\omega_1$ into $\R$, and let $D$ consist of the points of $X$ given by step functions with finitely many steps, rational break points and rational values. Any finite set of coordinates can be separated by rational intervals, so $D$ meets every basic open set.

For each $d\in D$ that some member of $A$ omits, choose such a member $S_d$. We claim that every $U\in A$ includes some $S_d$. By Step 1 take $V\in A$ with $V\ll U$ and $V\neq U$. There is $d\in D\cap U$ with $d\notin V$, since otherwise density would give $U\subseteq\cl V$, and so $U\subseteq\intr\cl V=V$. Now $S_d$ omits $d$ and $U$ does not, so $U\not\subseteq S_d$, and (i) gives $S_d\ll U$. This proves the claim. Enumerating the $S_d$ and using Step 1 repeatedly, we obtain $T_1\gg T_2\gg\cdots$ in $A$ such that every member of $A$ includes some $T_n$.

\emph{Step 3. A free coordinate.} The set $\cl T_{n+1}$ is compact and included in the open set $T_n$, so it is covered by finitely many basic open sets included in $T_n$. Each of these restricts only finitely many coordinates. Hence there is a finite set $F_n$ of coordinates such that a point of $\cl T_{n+1}$ stays in $T_n$ when its coordinates outside $F_n$ are changed at will. As $\omega_1$ is uncountable, there is a coordinate $i$ outside every $F_n$. By compactness there is a point $x\in\bigcap_n\cl T_n$. Whatever value we give to the $i$th coordinate of $x$, the resulting point lies in every $T_n$.

\emph{Step 4. The refinement.} Let $J_n=(\tfrac12-\tfrac1{n+2},\tfrac12+\tfrac1{n+2})$ and
\[
W_n=\intr\cl\bigl(T_n\cap\pi_i^{-1}(J_n)\bigr).
\]
These sets are regular open, and non-empty by Step 3. Moreover
\[
\cl W_{n+1}\subseteq\cl T_{n+1}\cap\pi_i^{-1}(\cl J_{n+1})\subseteq T_n\cap\pi_i^{-1}(J_n)\subseteq W_n,
\]
so $W_{n+1}\ll W_n$. Also $W_n\subseteq\intr\cl T_n=T_n$. So no region is included in all the $W_n$, since it would be included in every member of $A$. The distinct sets among the $W_n$ therefore form an abstractive set, and $A$ covers it. It does not cover $A$. For every member of $A$ includes some $T_n$, and so by Step 3 contains a point whose $i$th coordinate is $0$, whereas every point of $W_1$ has its $i$th coordinate in $[\tfrac16,\tfrac56]$.
\end{proof}

The space is compact, connected and in no way pathological by the standards of general topology. The proposition is not much of an objection to Whitehead, whose interest was in the space of experience. But it shows that his definition works because the spaces he had in mind have countable character, and not only because of what a point is. The definition through coverings gives the right answer in general, and gives it without the word ``converge''.

\subsection{The same regions, different points}

The results so far can be combined in a single example. Let $B=\RO([0,1])$. The order is fixed. Then:
\begin{itemize}
\item with the dense topology there are no points;
\item with the topology of finite joins the points are the ultrafilters of $B$, of which there are $2^{2^{\aleph_0}}$, forming an extremally disconnected space;
\item with the contact topology the points are the numbers in $[0,1]$.
\end{itemize}
Asking whether space, conceived as made of \emph{these} regions, has points is therefore not a well-posed question until a notion of covering has been given. Figure \ref{fig:hasse} arranges the possibilities.

\begin{figure}[ht]\centering
\begin{tikzpicture}[every node/.style={font=\small},box/.style={draw=ink,rounded corners=2pt,align=center,inner sep=5pt,text width=4.5cm}]
\node[box,fill=ink!22] (d) at (0,3.7) {\textbf{Dense topology}\\ arbitrary fusions cover\\ \emph{no points}};
\node[box,fill=ink!10] (f) at (-3.3,1.6) {\textbf{Finite joins}\\ finite fusions cover\\ \emph{points: ultrafilters}};
\node[box,fill=ink!10] (c) at (3.3,1.6) {\textbf{Contact topology}\\ contact is respected\\ \emph{points: the numbers in $[0,1]$}};
\node[box] (t) at (0,-0.5) {\textbf{Trivial topology}\\ only $p$ itself covers $p$\\ \emph{points: all proper filters}};
\draw[ink] (t)--(f)--(d) (t)--(c)--(d);
\draw[->,gray,thick] (6.1,-0.9)--(6.1,4.1);\node[gray,align=left,right] at (6.15,1.6) {more\\coverings,\\smaller\\space};
\end{tikzpicture}
\caption{Four topologies on the non-zero elements of $\RO([0,1])$, ordered by inclusion. The two in the middle are incomparable: finite joins make $(0,\frac12)$ and $(\frac12,1)$ cover $(0,1)$, which contact forbids, while in the contact topology a region is covered by the regions well inside it, which finite joins do not allow.}\label{fig:hasse}
\end{figure}

\section{Measure, supplementation and open regions}\label{sec:measure}

\subsection{The problem}

Some of the liveliest recent debate about pointless space concerns its size. \citet{arntzenius} observed that Lebesgue measure misbehaves on regular open regions, and \citet{russell} extracted from this a general inconsistency. In outline: suppose that parthood is a preorder, that regions are topologically gunky, so that every region is open, that the topology has a countable basis, that every region has parts of arbitrarily small size, and that size is countably subadditive, meaning that a fusion of countably many regions is no larger than the sum of their sizes. Then there is a contradiction. List the basic open regions $U_1,U_2,\dots$ inside a region of size $m$, and in each $U_i$ choose a region of size less than $m/2^{i+1}$. The chosen regions have total size at most $m/2$. But everything overlapping the big region overlaps one of them, so the big region is their fusion.

\subsection{A diagnosis}

In the language of this paper, the last step says that the small regions form a covering \emph{in the dense topology}. The argument tests a measure against the most liberal notion of composition there is. This suggests that we make the relativity explicit. Let $\mu$ assign sizes in $[0,\infty]$ to the regions in $P$, and let $J$ be a topology on $P$. Say that $\mu$ is \emph{$J$-subadditive} if $\mu(p)\le\sum_n\mu(q_n)$ whenever the parts $q_1,q_2,\dots$ of $p$ generate a $J$-covering sieve.

\begin{proposition}\label{prop:measure}
Let $P$ be the poset of non-empty open subsets of $\R$ and $\mu$ Lebesgue measure. Then $\mu$ is subadditive for the open-cover topology and not for the dense topology.
\end{proposition}
\begin{proof}
The first claim is the countable subadditivity of Lebesgue measure. For the second, enumerate the rationals in $(0,1)$ as $r_1,r_2,\dots$ and let $q_n\subseteq(0,1)$ be an open interval containing $r_n$ of length at most $2^{-n-2}$. Every open subset of $(0,1)$ overlaps some $q_n$, so the $q_n$ generate a dense sieve on $(0,1)$. Their lengths sum to at most $\frac14$, and $\mu((0,1))=1$.
\end{proof}

\begin{figure}[ht]\centering
\begin{tikzpicture}[xscale=10,every node/.style={font=\small}]
\draw[line width=3pt,ink!25] (0,0.9)--(1,0.9);\node[right] at (1.01,0.9) {length $1$};
\draw[gray] (0,0)--(1,0);
\foreach \m/\w in {0.5/0.125,0.3333/0.0625,0.6667/0.03125,0.25/0.0156,0.75/0.0078,0.2/0.006,0.4/0.005,0.6/0.005,0.8/0.005,0.1667/0.004,0.8333/0.004,0.1429/0.003,0.2857/0.003,0.7143/0.003,0.8571/0.003,0.125/0.0025,0.875/0.0025,0.1/0.002,0.9/0.002,0.7/0.002,0.05/0.002,0.95/0.002}
 \draw[line width=3pt,ink] ({\m-\w/2},0)--({\m+\w/2},0);
\foreach \x in {0,1}{\draw (\x,0.12)--(\x,-0.12);\node[below] at (\x,-0.14){$\x$};}
\node[below] at (0.5,-0.14){$r_1$};\node[below] at (0.3333,-0.14){$r_2$};\node[below] at (0.6667,-0.14){$r_3$};
\node[right] at (1.01,0) {total length $\le\frac14$};
\end{tikzpicture}
\caption{The first few of the intervals $q_n$. Continued for ever, they overlap every open part of $(0,1)$, so in the dense topology they make up the whole interval. In the open-cover topology they do not.}\label{fig:measure}
\end{figure}

The regions here are the same in both cases, and all of them are open. So gunkiness of the regions is not by itself the source of trouble. The trouble comes from gunkiness together with the claim that \emph{to overlap everything is to exhaust it}.

\subsection{The price of open covers}

If one keeps the open-cover topology, what must be given up? The poset of non-empty open subsets of $\R$ violates Strong Supplementation. The open set $\R\setminus\{0\}$ is a proper part of $\R$, and no open part of $\R$ is disjoint from it. Even the weak principle, that a proper part leaves some remainder, fails. The failure is characteristic of the localic view.

\begin{proposition}\label{prop:frame}
Let $L$ be a frame. The poset $L^+$ of its non-zero elements satisfies Strong Supplementation if and only if $L$ is a Boolean algebra.
\end{proposition}
\begin{proof}
If $L$ is Boolean and $p\not\le q$, then $p\wedge\neg q$ is a part of $p$ disjoint from $q$. Conversely, assume Strong Supplementation and let $a\in L$. Any non-zero $c\le\nn a$ satisfies $c\wedge a\ne0$, since otherwise $c\le\neg a\wedge\nn a=0$. So every part of $\nn a$ overlaps $a$, and hence $\nn a\le a$. A frame in which $\nn a=a$ for all $a$ is Boolean.
\end{proof}

So a frame is a system of regions with arbitrary joins but, in general, without remainders. Locale theory is not mereology with extra structure. It is mereology with the supplementation principle removed and with an explicit theory of covering in its place.

This helps to place the responses to the inconsistency. As \citet{russell} describes them, Arntzenius gives up the claim that all regions are open and works instead with measurable sets modulo sets of measure zero. That is again a complete Boolean algebra with its dense topology, so the notion of covering remains maximal and the stock of regions has changed. Since every family of disjoint non-zero elements of this algebra is countable, dense coverings reduce to countable joins, and measure behaves. Russell himself explores keeping gunk and giving up countable additivity, which amounts to testing measure against finite families only. Forrest gives up supplementation, and is on this point an ally of the locale theorist. \citet{lando} construct a further algebra of regions that respects both topology and measure.

The localic alternative keeps countable additivity and keeps every region open. In place of supplementation it offers a principled account of what it is for regions to make up a region. It also has a mature theory of measure behind it: a measure on a locale is a \emph{valuation} on its frame, and one version of integration theory can be developed for these with no reference to points \citep{vickers2008}. It does not, however, give everyone what they want. If the attraction of gunk was that the boundary point $0$ should make no difference, so that $\R\setminus\{0\}$ and $\R$ are the same region, the localic view must disappoint. In $\R$ with open covers there \emph{is} a point at $0$. Someone who wants no points, no boundary differences and full countable additivity with respect to fusion is asking for the dense topology and the open-cover topology at once.
\section{When the pieces are not parts}\label{sec:beyond}

So far regions have formed a partial order. Between two regions there was at most one relation of inclusion, and a covering was a family of parts. Everything we have seen could, with hindsight, have been discovered by a follower of Whitehead. The step that could not is the one Grothendieck actually needed.

\subsection{Sites on a category}

Definition \ref{def:top} generalises to an arbitrary category $\mathcal C$ with little change. A sieve on an object $c$ is a set of arrows into $c$ closed under precomposition, restriction to a part becomes pullback along an arrow, and the three axioms read as before \citep[Ch.~III]{maclane}. The objects are still to be thought of as pieces of space, but an arrow $d\to c$ need not be an inclusion. There may be several arrows from $d$ to $c$, and there may be non-trivial arrows from $c$ to itself.

A \emph{Grothendieck topos} is a category equivalent to $\Sh(\mathcal C,J)$ for a small site. From any such topos one can extract a locale, whose frame is the lattice of subobjects of the terminal sheaf. This is its \emph{localic reflection}. By \eqref{eq:localic}, if $\mathcal C$ is a poset nothing is lost in passing to it. In general a great deal may be.

\begin{example}\label{ex:bg}
Let $G$ be a group, regarded as a category with one object and the elements of $G$ as arrows. With the trivial topology, sheaves are sets with an action of $G$. The terminal sheaf is the one-element set with trivial action, and its only subobjects are itself and the empty set. So the localic reflection is a single point. A theory of regions and parts applied to this space would report that it contains one region, with no proper parts, and stop. But the topos remembers $G$. It has one point up to isomorphism, and that point has $G$ as its group of automorphisms.
\end{example}

\begin{example}\label{ex:etale}
Let $k$ be a field and $X=\Spec k$. As a topological space $X$ is a single point, whatever $k$ may be. In the étale topology $X$ is covered by the spectra of finite separable extensions of $k$, which are not parts of $X$ in any sense. The resulting topos is the category of sets with a continuous action of the absolute Galois group of $k$, and the cohomology of this topos is Galois cohomology. So the field of real numbers and the field of rational numbers, which are indistinguishable as spaces of points or of open regions, are quite different as toposes.
\end{example}

The second example is the germ of étale cohomology. It is also the clearest demonstration that Grothendieck's step is not simply Whitehead's repeated at a higher level of generality. Whitehead removed points and kept parts. Grothendieck saw that parts too may be dispensed with, provided one keeps coverings. An étale covering of $X$ ``unwinds'' $X$ in a way for which no analysis into regions of $X$ gives a clue. Figure \ref{fig:cover} gives the topological picture that lies behind this.

\begin{figure}[ht]\centering
\begin{tikzpicture}[every node/.style={font=\small}]
\begin{scope}
\draw[gray!60] (0,0) ellipse (1.6 and 0.5);
\draw[line width=3pt,ink,opacity=.75] plot[domain=-20:200,samples=60] ({1.6*cos(\x)},{2.0+0.5*sin(\x)});
\draw[line width=3pt,warn,opacity=.75] plot[domain=160:380,samples=60] ({1.6*cos(\x)},{1.55+0.5*sin(\x)});
\draw[->] (0,0.98)--(0,0.62);
\draw[very thick] (0,0) ellipse (1.6 and 0.5);
\node at (0,-0.95) {covered by parts: two arcs};
\end{scope}
\begin{scope}[xshift=6.6cm]
\draw[very thick,ink] plot[domain=0:720,samples=200,smooth] ({1.6*cos(\x)},{1.95+0.5*sin(\x)-0.42*cos(\x/2)});
\draw[->] (0,0.98)--(0,0.62);
\draw[very thick] (0,0) ellipse (1.6 and 0.5);
\node at (0,-0.95) {covered by a map: one circle, wound twice};
\end{scope}
\end{tikzpicture}
\caption{Two ways of covering a circle. On the left the pieces are regions of the circle. On the right the piece is a single circle that runs round twice, and it is not a part of the circle below. The curve appears to cross itself only because it is drawn in the plane. Étale coverings are the algebraic counterpart of the second kind.}\label{fig:cover}
\end{figure}

\subsection{Points with symmetries}

The examples also show that points of a topos are not like the points of a space. In a localic topos coming from a Hausdorff space the points form a set, and two of them are either the same or have nothing to do with each other. In general the points form a category. A point may have non-trivial automorphisms, as in Example \ref{ex:bg}, and there may be non-invertible maps between points.

There may also be too few of them. A topos \emph{has enough points} if its points suffice to detect isomorphisms of sheaves. By a theorem of Deligne \citep[VI]{sga4} every coherent topos has enough points, and this covers, for example, the étale toposes of algebraic varieties. But $\Sh(B)$, for $B$ an atomless complete Boolean algebra, has none at all, by Proposition \ref{prop:gunk}. Grothendieck's metamorphosis of space thus includes, as a rather special case, the space of the friends of gunk.

\subsection{Back to regions}

How far do general toposes go beyond region-based spaces? Two theorems, which deserve to be better known among philosophers of space, say that the gap can be measured.

\begin{theorem}[\citealp{joyaltierney}]\label{thm:jt}
Every Grothendieck topos is equivalent to the category of equivariant sheaves for some groupoid in the category of locales.
\end{theorem}

\begin{theorem}[\citealp{barr}]\label{thm:barr}
For every Grothendieck topos $\mathcal E$ there is a complete Boolean algebra $B$ and a surjective geometric morphism $\Sh(B)\to\mathcal E$.
\end{theorem}

The first says that a general topos is what one gets from a point-free space of regions by letting it have symmetries: a locale of ``places'', together with a locale of ``ways of identifying places''. Example \ref{ex:bg} is the case of one place and a group of ways of identifying it with itself. What is missing from the region-based picture is therefore not some unrelated kind of structure. It is \emph{identification}.

The second theorem has a striking mereological reading. By \eqref{eq:mer}, $\Sh(B)$ is the topos of sheaves on the classical mereology $B^+$ for the topology of fusion. So \emph{every space in Grothendieck's sense is the image of a classical mereology}. Barr himself remarked that a complete atomic Boolean algebra is the same thing as a set, and that a general complete Boolean algebra may be thought of as a generalised set, possibly without points. A surjection from such a thing plays the part that a surjection from a discrete set of points plays for an ordinary space. When there are not enough points to cover a space, there is always enough mereology.

One should not get carried away. The surjection is far from injective, the algebra $B$ is not canonical, and the theorem does not reduce the geometry of $\mathcal E$ to parts and wholes any more than the surjection from the discrete set $\R$ to the line reduces topology to set theory. But it does show that Leśniewski's notion and Grothendieck's are related by more than analogy.

\subsection{Mereology in a topos?}

Is there a theory of parthood suited to general sites? The obvious candidate for ``part of $c$'' is a monomorphism into $c$, or more precisely a subobject. In any topos the subobjects of an object form a Heyting algebra, so parthood in this sense obeys the laws of open regions rather than those of classical mereology, and by the argument of Proposition \ref{prop:frame} supplementation fails unless the logic is Boolean. A more radical candidate is to let any arrow $d\to c$ count as a way in which $d$ is a part of $c$, as \citet{protin} proposes. Parthood is then no longer a relation but a family of distinct relations. The same thing can be part of another in several ways, and can be part of itself in a non-trivial way. Whether anything so liberal deserves the name of parthood is doubtful. What Section \ref{sec:mereology} suggests is that the notion worth generalising is not parthood but composition. For that the generalisation already exists, and it is the notion of a covering family.

\section{What are point-free theories theories of?}\label{sec:phil}

\subsection{Coverings as a primitive}

The formal results support a claim about ideology, in Quine's sense. A point-free theory of space needs, besides a domain of regions and an ordering of them by parthood, some notion of what it takes to make up a region. Classical mereology obscures this need, because it \emph{defines} fusion from parthood, and so appears to require no further notion. Proposition \ref{prop:largest} shows what the definition does. It selects, from all the notions of covering that the ordering allows, the most liberal one that does not make something out of nothing. That is a reasonable default. It is not a conceptual truth, and it is the wrong choice if one wants the regions to make up a space like the one we seem to live in.

Mereotopology has recognised for a long time that parthood is not enough. The usual conclusion has been that a second \emph{relation between regions} is needed. By Theorem \ref{thm:contact} that relation does its work by determining a notion of covering. Contact is one way to specify a topology. Specifying a class of admissible open covers is another, and giving a few generating rules, as in Example \ref{ex:rational}, is a third. The advantage of taking covering as the primitive is that it puts these on the same footing, so that they can be compared. It also applies where contact makes no sense, as in Section \ref{sec:beyond}.

Someone may object that covering is a relation between a region and a \emph{family} of regions, and so logically more complex than contact, which is a binary relation between individuals. The objection has some force for those who wish to keep to first-order theories of individuals. But the fusion axiom of classical mereology already quantifies over families or uses schemata or plurals to the same effect. A theorist who accepts Unrestricted Fusion in full strength cannot complain that covering is a notion of the wrong logical type.

\subsection{Is parthood then secondary?}

A stronger claim suggests itself. By (T1)--(T3), and for a subcanonical site, parthood can be defined from covering: by \eqref{eq:subcan} $p\le q$ if and only if $p$ is covered by some family of common parts of $p$ and $q$. This is circular as it stands, since ``part'' occurs on the right. One can do better by taking as primitive a relation $p\lhd U$ between regions and arbitrary sets of regions, ``$p$ is covered by $U$'', as is done in formal topology \citep{sambin,coquand}. One then defines $p\le q$ as $p\lhd\{q\}$. On this approach parthood is the limiting case of covering, in which the family has a single member. I do not claim that this settles any question of metaphysical priority. It does show that the familiar order of explanation, with parthood first and composition defined, can be reversed without loss.

\subsection{Three senses of ``pointless''}

The word is used of three different conditions that the examples have separated.
\begin{enumerate}[label=(\roman*)]
\item \emph{Points are not primitive.} The theory does not mention points among its basic notions. Every theory considered here is pointless in this sense, including the presentation of the real line in Example \ref{ex:rational}.
\item \emph{No region is minimal.} Every region has a proper part. This holds of the open subsets of $\R$ under any topology.
\item \emph{There are no points.} No filter satisfies (P1) and (P2).
\end{enumerate}
Whitehead held (i) and (ii), and he wanted to \emph{construct} points, hence to deny (iii). The defender of gunk typically asserts (ii) and (iii), and may think the second follows from the first. It does so when composition is fusion, by Proposition \ref{prop:gunk}, and not otherwise. Locale theory is committed only to (i). Of the locales that satisfy (iii), many are of independent interest, but the fact that a space is described without points is no reason to think that it has none.

\subsection{Presentation and reality}

Many sites present the same topos. In Grothendieck's hands this became a method: to understand a topos, find a convenient site for it, and pass freely between sites. \citet{caramello} has made such passages the basis of a general programme.

The consequences for the ontology of regions are worth spelling out. Suppose one theorist believes that space consists of all regular open regions, another believes in discs, and a third in rational rectangles. As long as each equips the regions with the appropriate notion of covering, they describe the same space, in the clear sense that sheaves, points, cohomology and measures are the same. It is tempting to conclude that there is no fact of the matter about which regions exist, and that only the invariant structure is real. That would be structuralism about regions, parallel to the familiar structuralism about points that is prompted by the symmetries of Euclidean space. The temptation should be handled with care, because equivalence of toposes is a mathematical relation, and whether it preserves everything metaphysically relevant is not a mathematical question. Discs have centres and radii, and arbitrary regions do not. But at least the burden of argument has shifted. Someone who holds that the choice between discs and rectangles is a substantive question about space should say what it is about space that depends on it.

A similar remark applies to relationism. It is sometimes suggested that point-free approaches favour a relational view of space, because they dispense with a substratum of points. The formalism is in fact neutral. A substantivalist about regions can take the poset to consist of concrete parts of an independently existing space. A relationist can take it to consist of possible locations of bodies, with coverings expressing constraints on where a body can be if it is somewhere. Neither reading is forced by the mathematics.

\subsection{Observation}

There is one respect in which Whitehead's motivation is better served by coverings than by his own constructions. He wanted the concepts of geometry to be answerable to experience, in which only extended regions are given. On a reading associated especially with \citet{vickers1989}, the elements of a frame are finitely observable properties. Finite conjunctions and arbitrary disjunctions of such properties are observable, whereas negations in general are not, because to observe that something is \emph{not} the case may take infinitely long. On this reading the failure of supplementation in Proposition \ref{prop:frame} is to be expected. That $x$ lies in the open interval $(0,1)$ can be verified by a sufficiently precise measurement. That $x$ lies outside it cannot be verified if $x$ is an end point. To demand remainders is to demand that whatever is not observably in $q$ be observably out of it.

If that is right, then Boolean algebras of regions, on which the tradition stemming from Whitehead settled, are less faithful to his epistemological starting point than the frames that he did not consider. They treat a region and its complement symmetrically, and experience does not.

\subsection{What this does not show}

Three cautions are in order.

\emph{No influence is claimed.} I know of no evidence that Grothendieck had read Whitehead, or that Whitehead's ideas contributed to sheaf theory. Leray, Cartan and Serre are Grothendieck's sources. The two traditions converged on a common structure from different problems, which is more interesting than influence would have been.

\emph{This is topology, not geometry.} The title of this paper follows the usage of the region-based literature, but nothing above captures length, angle, congruence or straightness. Whitehead defined straight lines through ovals, and Tarski recovered the whole of Euclidean geometry from spheres and parthood. Point-free topology supplies the space on which such structure might live. How best to supply the structure itself is a question that locale theorists have not made central. For theories with a metric or affine character one has to look elsewhere, for instance at the survey of \citet{gerla} or at \citet{hellman}.

\emph{The arguments were classical.} Complements, maximal filters and the identification of the regular elements with a Boolean algebra were used freely. Locale theory and formal topology are at their best when one avoids these. \citet{massas} gives a choice-free version of de Vries duality. A constructive treatment of Sections \ref{sec:mereology} and \ref{sec:contact} would have to begin by asking whether \emph{overlap}, a positive notion, should be taken as primitive in place of disjointness.

\subsection{Open questions}

I end with some questions that seem to me to deserve attention.

\begin{enumerate}
\item \textbf{Which topologies come from contact?} By Theorem \ref{thm:contact} a relation $\ll$ determines a topology on $B$ whose locale is compact and regular. Is there a direct characterisation of the topologies on a Boolean algebra that arise in this way? For the locally compact case, how should Roeper's predicate of boundedness be incorporated?
\item \textbf{Weaker mereologies.} Philosophers have studied many systems between the bare theory of partial order and classical mereology. For each of them one can ask which notion of covering makes its regions faithfully represented. In particular, is there a natural largest subcanonical topology that serves for theories in which Strong Supplementation fails? The canonical topology is an obvious candidate, and its mereological meaning has not been examined.
\item \textbf{Composition without parthood.} Can a philosophically satisfying general theory of composition be based on the axioms for covering families in an arbitrary category? Such a theory would treat the covering of $\Spec k$ by $\Spec k'$ in Example \ref{ex:etale} as a case of composition in which the components are not parts.
\item \textbf{Boundaries.} \citet{casati} and others have argued that boundaries are dependent particulars, neither regions nor sets of points. In locale theory every open region has a boundary that is itself a sublocale. Is this the notion they need?
\item \textbf{Geometry proper.} What must be added to a site of regions to recover affine or metric structure in a way that is invariant under change of site? A positive answer would amount to a point-free geometry in the full sense that Whitehead intended.
\end{enumerate}

\section{Conclusion}

Whitehead asked how the points of geometry could be obtained from the regions of experience. Grothendieck asked what a space must provide if one is to do sheaf theory on it. The first question led to a theory of parts and contact, the second to a theory of coverings. I have tried to show that the second theory contains the first in an exact sense. Classical mereology is what results when regions are covered by whatever leaves nothing out. Mereotopology is what results when they are covered by whatever leaves out no interior part, up to finitely many pieces. The axioms on which both traditions insist, Strong Supplementation and the extensionality of contact, say that the regions survive the construction. The points that can be recovered, if there are any, are those the coverings permit.

If there is a moral, it is that ``What are the ultimate parts of space?'' may be the wrong question for a point-free philosophy of space to ask. It is a descendant of the question to which ``points'' was the original answer. A better one is: what does it take for some pieces to make up a whole?

\setlength{\bibsep}{3pt plus 1pt}

\end{document}